\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Conditional mixing of stationary random fields under noisy observations in two dimensions},pdfauthor={Yan Ru Pei},pdfkeywords={conditional mixing, hidden Markov fields, binary symmetric channel, Gaussian channel, spin glass, site overlap}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\pr}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\newcommand{\HH}{\mathcal H}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\DeclareMathOperator{\tr}{tr}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Conditional mixing of stationary random fields\\under noisy observations in two dimensions}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25126968}}
\begin{document}
\maketitle
\begin{abstract}
Observe a stationary binary Markov field on the square lattice through independent flips with a common error probability strictly between zero and one half. Once all observations are given, how much more can the true spins outside a large box tell us about a fixed local event? We prove that the gain tends to zero for every such error probability. This proves the stationary case of a conjecture of Rebeschini and van Handel, even without assuming mixing of the prior. We also treat Gaussian noise, known random environments and local binary functions of a finite-state field. For local functions the conclusion applies to the observed quantities themselves. In every dimension the true signals and the reports have the same exterior tail when the environment is known. The proof varies the sampling noise while keeping a likelihood ratio fixed. Its expected change is bounded by the entropy of a boundary layer. For the two-dimensional Gaussian Edwards--Anderson model we obtain a thermodynamic limit for prediction of bonds from a noisy sample and show that a sufficiently small prediction gain at weak signal rules out site order.
\end{abstract}

\section{How much does the exterior tell us?}

Suppose that each sign in a random field is independently reported incorrectly with probability $p$. A second observer sees the same reports and is also shown the true signs outside a large square. Will the two observers eventually give the same probability to any fixed local event?

Rebeschini and van Handel \cite[Definition~5.6 and Conjecture~5.10]{RvH} ask for this form of conditional mixing on the square lattice when the underlying binary Markov field is mixing. We prove it for stationary fields at every $0<p<1/2$. We do not require the prior to be mixing. Stationarity is an extra assumption relative to the conjecture as stated. The result compares the two conditional laws under the sampled data and exterior. It gives no uniform bound over prescribed exteriors.

\paragraph{Model.}
Let $(J,S)$ be stationary on $\Z^d$, $d\ge1$. The environment $J$ is observed in full and may be constant. All coordinate spaces are standard Borel, and the hidden spins $S_x$ take values in a common finite alphabet. Assume that, given $J$ and the spins outside any finite cube, the conditional law inside depends on the exterior spins only through a layer of fixed width adjacent to the cube. This includes finite-range Gibbs laws with hard constraints.

At each $x$ take $m$ binary signals $X_{x,j}\in\{-1,1\}$, $1\le j\le m$, defined by translating fixed functions of $J$ and of the spins within a fixed distance of the anchor $x$. Write $i=(x,j)$. Conditional on $(J,S)$ the reports $Y_i$ are independent. We consider the following two models with parameter $b$.
\begin{align*}
 \text{Binary}\qquad &\pr_b(Y_i=X_i\mid J,S)=b,\qquad
      Y_i\in\{-1,1\},\quad 1/2<b<1,\\
 \text{Gaussian}\qquad &Y_i=b X_i+Z_i,\qquad b>0,
\end{align*}
where the $Z_i$ are independent standard normals independent of $(J,S)$. Thus $p=1-b$ in the first model.

For the centered cubes $B_r=[-r,r]^d\cap\Z^d$ define
\[
 \HH=\sigma(J,Y),\qquad
 \HH_*=\bigcap_{r\ge1}\sigma(J,Y,S_{B_r^c}).
\]
Complete all fields under the joint law before intersecting. In particular, $\HH_*$ is formed by adjoining the observations \emph{before} taking the exterior limit.

\begin{theorem}\label{th:mix}
In dimensions one and two, for every fixed allowed $b$ and every bounded measurable function $f$ of the signal field,
\begin{equation}\label{eq:mix}
 \E_b[f(X)\mid\HH_*]=\E_b[f(X)\mid\HH]\qquad\text{almost surely}.
\end{equation}
In every dimension~\eqref{eq:mix} holds outside an at most countable set of parameters for each model and prior.
\end{theorem}

For direct observations $X_x=S_x\in\{-1,1\}$ this means
\[
 \lim_{r\to\infty}\E_b\left|
 \pr_b(A\mid J,Y,S_{B_r^c})-\pr_b(A\mid J,Y)\right|=0
\]
for every local spin event $A$, by reverse martingale convergence. Cubes suffice by the ordering of conditional projections. For observations of nearest-neighbor products $X_{xy}=S_x S_y$, the same conclusion holds for every spin-flip invariant local event, since products along paths determine the relative spins. Example~5.8 of \cite{RvH} shows why one must distinguish these two assertions.

\begin{theorem}\label{th:tail}
In every dimension, for each fixed allowed $b$,
\begin{equation}\label{eq:tail}
 \bigcap_{r\ge1}\sigma(J,X_{B_r^c})
 =
 \bigcap_{r\ge1}\sigma(J,Y_{B_r^c})
 \qquad\text{modulo null sets}.
\end{equation}
Here the subscripts refer to anchors and include all signal types.
\end{theorem}

Theorem~\ref{th:tail} identifies what can be recovered from noisy data arbitrarily far away. Theorem~\ref{th:mix} concerns a different question, the effect of revealing distant spins after seeing the data everywhere. We will also show that in two dimensions the accuracy of Gaussian bond prediction in a spin glass has a limit at every positive signal strength. Its behavior near zero gives a test for site order.

\paragraph{Method and related work.}
Theorems 4.5 and 4.12 of \cite{RvH} concern time filtering, and Theorem 5.12 treats spatial observations under monotonicity and uniqueness assumptions. Our argument uses a comparison of volume fluctuations with surface costs, in the spirit of Aizenman and Wehr \cite{AW}. For agreement of translation-covariant Gibbs measures on observables coupled to Gaussian disorder see Dario, Harel and Peled \cite[Theorem~3]{DHP}. Here we compare two estimates in a joint law that also contains the true hidden field. The noise can be discrete.

Boundary information can be differentiated by varying the channel, as in the area theorem of M\'easson et al.\ \cite{area} and the Gaussian information and estimation identity of Guo, Shamai and Verd\'u \cite{GSV}. Integration gives an almost-everywhere statement. To handle a prescribed noise level we keep both likelihoods at that level and change only the law used to average their log ratio. A change of order the inverse square root of the volume preserves local approximations, even when multiplied by an arbitrarily large fixed constant. In two dimensions this is the scale at which a nonzero local effect would exceed the surface bound.

Recovery of a whole zero-entropy signal from independent noise has a long history, including work of Furstenberg, Peres and Weiss \cite{FPW}. For the difference between recovery under a given prior and a rule valid for every signal in a class see Lev, Peled and Peres \cite{LPP}. In~\eqref{eq:tail} the signal field itself can have positive entropy per site.

\section{Information about the exterior}

Write $B$ for a cube of side $L$, $V=L^d$, and $I_B$ for the $mV$ observation indices anchored in $B$. Choose a fixed integer $r_0$ at least one and at least the spin radius of the signals in the maximum norm. Remove an inner boundary strip of width $r_0$ from $B$ to obtain a smaller cube $B^-$. Let $W=S_{(B^-)^c}$, including the removed strip. Each report omitted from $I_B$ then uses only spins in $W$.

At a fixed $b$ write $p_b$ for conditional mass functions or Lebesgue densities of the reports in $I_B$, always with the stated conditioning. Consider the function
\[
 G_B^b(J,W,y)=\log\frac{p_b(y\mid J,W)}{p_b(y\mid J)} .
\]
Use the versions given by mixing the channel densities over the conditional law of the finite signal vector. All logarithms are natural. Define
\begin{equation}\label{eq:budget}
 H_B^b(c)=\E_c G_B^b(J,W,Y_{I_B}),\qquad
 0\le H_B^b(b),\qquad H_B^b(c)\le C L^{d-1}.
\end{equation}
Here only the sampling parameter changes to $c$, and $C$ is independent of the parameters and $L$.

Indeed $H_B^b(b)$ is conditional mutual information. For the upper bound, the numerator depends on $W$ through at most $C_1 L^{d-1}$ spins $U$ in a shell. Include both the pins needed for the law inside $B^-$ and all exterior spins used directly by the reports in $I_B$. The denominator is a mixture over $U$, so at the actual shell values
\[
 G_B^b(J,W,y)\le -\log\pr(U\mid J).
\]
The expectation of this bound is at most $C_1 L^{d-1}$ times the logarithm of the alphabet size. The distribution of $(J,S)$ is unchanged at $c$. This argument needs no positive lower bound on probabilities of spin patterns. For fixed $B$ the functions integrated in~\eqref{eq:budget} are integrable. The binary log ratio is bounded, and the Gaussian log ratio is bounded in absolute value by $2b\sum_{i\in I_B}|y_i|$ by comparing any two signal patterns.

\subsection{Changing one report}

Use the following conditional expectations at the \emph{fixed} parameter $b$. For $i\in I_B$ let
\[
 M_i=\E_b[X_i\mid J,Y_D],\qquad
 M_i^*=\E_b[X_i\mid J,Y_D,W],
\]
where $D=I_B\setminus\{i\}$ in the binary model and $D=I_B$ in the Gaussian model. The dependence on $B$ is understood. Let
\[
 g_b(z)=
 \begin{cases}
 \displaystyle\log\frac{1+(2b-1)z}{1-(2b-1)z} &\text{in the binary model},\\[4pt]
 bz &\text{in the Gaussian model}.
 \end{cases}
\]
In both cases
\begin{equation}\label{eq:deriv}
 \frac{d}{dc}H_B^b(c)=\sum_{i\in I_B}\E_c D_{B,i}^b,\qquad
 D_{B,i}^b=X_i\{g_b(M_i^*)-g_b(M_i)\}.
\end{equation}
In particular these local terms are bounded by a constant depending only on $b$.

For the binary model differentiate the independent probabilities of a correct report one at a time. The change from $Y_i=-1$ to $Y_i=1$ in the log density conditional on all other reports and $J$ is $g_b(M_i)$. With the exterior given it is $g_b(M_i^*)$. The change from incorrect to correct multiplies their difference by $X_i$. For the Gaussian model insert $Y_i=c X_i+Z_i$. The derivative with respect to $y_i$ of the log mixture density is $bM_i-y_i$ and likewise with the exterior given. The $y_i$ terms cancel. Bounded derivatives justify differentiation under the integral.

\subsection{The limit at the matched law}

For a fixed type $j$ let $i=(0,j)$. Define $\F_i$ and $\F_i^*$ by the formulas for $\HH$ and $\HH_*$ respectively, omitting report $i$ in the binary case only. Put
\[
 m_i=\E_b[X_i\mid\F_i],\qquad m_i^*=\E_b[X_i\mid\F_i^*].
\]
When the cube contains the origin increasingly far from its boundary, $M_i$ and $M_i^*$ converge in $L^2(\pr_b)$ to $m_i$ and $m_i^*$, respectively. For $M_i$ use increasing observation windows. For $M_i^*$ one may add all reports anchored outside $B$, since their inputs are known given $J,W$ and their noise is independent. Now use decreasing exterior fields. Both convergences are uniform in the placement of $B$ at a given minimum depth tending to infinity. Indeed the first projection lies between that for an inscribed centered cube and the full observation projection. The second lies between the limiting projection with the exterior and that for an inscribed centered cube with its exterior given. For nested fields the squared distance of projections is the difference of their squared norms.

By stationarity and boundedness, neglecting a vanishing fraction of anchors near the boundary gives, with $h_b(z)=z g_b(z)$,
\begin{align}
 \lim_{L\to\infty}V^{-1}(H_B^b)'(b)
 &=\sum_{i=(0,j)}\E_b\big[h_b(m_i^*)-h_b(m_i)\big]=:a(b)\ge0 .
 \label{eq:a}
\end{align}
Condition $X_i$ on $\F_i^*$ in the first term and on $\F_i$ in the second. Since $\E_b[m_i^*\mid\F_i]=m_i$, the inequality follows from conditional Jensen. Indeed $h_b''(z)=4u/(1-u^2z^2)^2$ for $u=2b-1$ in the binary model and $h_b''(z)=2b$ in the Gaussian model. Strict convexity shows that $a(b)=0$ gives equality of the two predictors at every site almost surely.

\section{A fixed channel in dimensions one and two}

Fix $A>0$. We claim that
\begin{equation}\label{eq:shift}
 \lim_{L\to\infty}\sup_{b\le c\le b+A/\sqrt V}
 \left|V^{-1}(H_B^b)'(c)-a(b)\right|=0 .
\end{equation}
Use large enough $L$ that the whole interval is allowed. On the field of $(J,S,Y_{I_B})$, the second moment at $b$ of the density of the law at $c$ relative to that at $b$ is
\[
 \begin{cases}
 (1+(c-b)^2/[b(1-b)])^{mV} &\text{in the binary model},\\
 \exp(mV(c-b)^2) &\text{in the Gaussian model}.
 \end{cases}
\]
This follows conditional on $(J,S)$ by independence. Write $K_{A,b}$ for a uniform bound on the square root of the second moment over this interval.

For each type approximate the random variable $X_i(g_b(m_i^*)-g_b(m_i))$ in $L^2(\pr_b)$ within $\epsilon$ by a bounded function of $(J,S)$ and the reports in a fixed finite window about the origin. At any sufficiently deep anchor the translate of this approximant differs from $D_{B,i}^b$ there by at most $2\epsilon$ in $L^2(\pr_b)$, by the projection limits and continuity of $g_b$. Its $L^1(\pr_c)$ error is thus at most $2K_{A,b}\epsilon$. The expectation of the approximant itself changes by $o(1)$ uniformly, since the likelihood ratio on a fixed window tends to one in $L^2(\pr_b)$. This argument changes measure only on finitely many reports. Sum over the anchors, use the bound on~\eqref{eq:deriv} near the boundary, then let $\epsilon$ tend to zero with $A$ fixed. This proves~\eqref{eq:shift}.

By integration and~\eqref{eq:budget},
\[
 A\sqrt V\,(a(b)+o(1))=H_B^b(b+A/\sqrt V)-H_B^b(b)\le C L^{d-1}.
\]
For $d\le2$ the right side divided by $\sqrt V$ is bounded by $C$ independently of $A$. Let $L$ tend to infinity first and then $A$ to infinity. This proves $a(b)=0$ at the prescribed parameter.

\section{Other dimensions and recovery}

\paragraph{A countable exceptional set.}
The derivative of the matched information $b\mapsto H_B^b(b)$ is $(H_B^b)'(b)$, since the derivatives of the two log likelihoods with respect to their own parameter have mean zero at the matched law. This follows by integrating the derivatives of the normalized densities. For the Gaussian mixtures the scores on compact parameter intervals are bounded by a constant times $|I_B|+\sum_i |Y_i|$. At the matched law each summand in~\eqref{eq:deriv} has nonnegative expectation by conditional Jensen as in~\eqref{eq:a}, already in finite volume. Integration on any compact parameter interval followed by division by $V$ gives a bound $C/L$ by~\eqref{eq:budget}. Fatou's lemma gives $a(b)=0$ almost everywhere.

For a given type, $\E_b m_i^2$ and $\E_b(m_i^*)^2$ are nondecreasing in $b$. Indeed more accurate reports simulate less accurate ones by independent flips or by rescaling and adding independent Gaussian noise. Apply conditional Jensen first with finite windows, with or without the true exterior, and pass to the limit. The same argument works when report $i$ is omitted. The two functions agree almost everywhere and hence at all their common continuity points. The projection identity now gives $m_i=m_i^*$ almost surely outside an at most countable set of parameters.

\paragraph{From individual means to all signals.}
Fix a parameter where the means agree for all types. In the binary case restore the omitted report. In a finite window the update for either estimate, given $Y_i=y_i$, is
\[
 z\longmapsto\frac{z+(2b-1)y_i}{1+(2b-1)y_i z}.
\]
It passes to both projection limits. Thus in both models the one-coordinate means conditional on $\HH$ and $\HH_*$ agree.

To see why this determines the joint law, take a finite set of indices $D$ and change their recorded outputs. In the binary model flip them, and in the Gaussian model add one to each. The edit preserves null sets of the joint law of $(J,S,Y)$ since the channel densities are strictly positive. At fixed $(J,S)$ only finitely many factors change. In either of the two posteriors the edit multiplies the density on signals, up to normalization, by
\begin{equation}\label{eq:edit}
 \prod_{i\in D}(1+t_i X_i),\qquad
 0<|t_i|<1.
\end{equation}
More explicitly, if $l_i(x)$ is the ratio of the new channel density to the old at input $x$, then
\[
 t_i=\frac{l_i(1)-l_i(-1)}{l_i(1)+l_i(-1)},\qquad 0<|t_i|<1.
\]
Indeed for a flip $l_i(x)=(1-(2b-1)Y_i x)/(1+(2b-1)Y_i x)$, and for a Gaussian shift it is proportional to $e^{bx}$. To justify the formula even for the intersection field, apply Bayes' rule in finite boxes containing all edited indices and then pass to the limits of the conditional moments. These limits hold simultaneously at the original and edited samples, by equivalence of the laws and countability of the products and edits.

Suppose all moments of products of at most $k$ distinct signals agree. For $|D|=k$ the normalizing expectations in~\eqref{eq:edit} then agree. Equality of the edited means of $X_j$, $j\notin D$, gives equality for the product over $D\cup\{j\}$ by expansion, since $\prod_{i\in D}t_i\ne0$. Induction and the finite binary moment expansion prove Theorem~\ref{th:mix}.

\paragraph{Proof of Theorem~\ref{th:tail}.}
At a parameter where~\eqref{eq:mix} holds, an event in the left field of~\eqref{eq:tail} belongs to $\HH_*$ by locality, and to $\sigma(J,X)$. Hence it belongs to $\HH$ by~\eqref{eq:mix}, extended to functions of $(J,X)$ by conditioning and a monotone class argument. The same measurability holds at every more informative parameter. Indeed simulate the weaker reports from the stronger ones with independent randomness. The event, being a function of $(J,S)$, cannot depend on this additional randomness given the stronger data. Every parameter has a weaker one outside the exceptional set.

Any finite set of reports may now be dropped. Given $J,S$ and the remaining reports, the omitted reports have an everywhere positive density relative to a fixed reference probability. Replacing them by independent draws from that reference gives an equivalent joint law. The same decoding identity therefore holds with this independent randomness, which can again be integrated out. This proves inclusion in the right field.

Conversely, given $(J,S)$, the reports are independent. Any event in the right field has conditional probability zero or one, by the tail zero-one law. Indeed for almost every conditioning value its versions outside each finite cube agree almost surely under the conditional law. Its indicator equals this conditional probability, which can be computed using only $J$ and the signals outside any chosen cube. This proves the reverse inclusion.
\hfill$\square$

\section{Prediction in a spin glass}

Consider the zero-field Edwards--Anderson model on a free square $\Lambda_L=\{1,\ldots,L\}^2$, with $V=L^2$. On its set $E_L$ of nearest-neighbor bonds take independent standard Gaussian couplings $J_e$. At fixed $0<\beta<\infty$, sample spins $S_x\in\{-1,1\}$ according to
\[
 \mu_{L,J}(S)\ \propto\ \exp\left(\beta\sum_{e=xy\in E_L} J_e X_e\right),
 \qquad X_e=S_xS_y .
\]
Use one sample and report $Y_e(t)=\sqrt t X_e+Z_e$ with independent standard Gaussian noise, independent of everything else. The observer knows $J$. Given $J$ and $Y(t)$ the Gibbs exponent has coefficients $\beta J_e+\sqrt t Y_e(t)$. For the noisy bond experiment in a ferromagnetic Ising model see Sun et al.\ \cite[Sec.~II]{Sun}. Here the goal is to predict the bonds in a spin glass, and to relate the gain to order in the original system without observations.

Define the mean square of the predictor per site and its baseline by
\begin{equation}\label{eq:pred}
 M_L(t)=V^{-1}\sum_{e\in E_L}\E\left[\E[X_e\mid J,Y(t)]^2\right],
 \qquad q_L=M_L(0).
\end{equation}
The difference $M_L(t)-q_L$ is the reduction in mean squared prediction error per site. We use the stationary law $\nu$ of the couplings and one Gibbs configuration on $\Z^2$. Its existence and uniqueness are given by \cite[Theorem~1]{stationary}. Extend this law by independent observation noise. Let $e_1,e_2$ denote the two bonds from the origin in the positive coordinate directions. Put
\begin{align*}
 M(t)&=\sum_{j=1}^2\E_\nu\left[\E_\nu[X_{e_j}\mid J,Y(t)]^2\right],\\
 q_*&=\sum_{j=1}^2\E_\nu\left[\E_\nu[X_{e_j}\mid\G]^2\right],
 \qquad \G=\bigcap_{r\ge1}\sigma(J,S_{B_r^c}),\\
 q&=2-\beta^{-1}\sum_{j=1}^2\E_\nu[J_{e_j}X_{e_j}] .
\end{align*}
In particular $M(0)$ uses only $J$. The field $\G$ also retains the spin tail.

\begin{theorem}\label{th:limit}
For every $t>0$, $M_L(t)\to M(t)$. The function $M$ is continuous on $(0,\infty)$ and
\begin{equation}\label{eq:three}
 \lim_{L\to\infty}q_L=q,\qquad
 M(0)\le q\le q_*=\lim_{t\downarrow0}M(t).
\end{equation}
For the centered signal $X-\mu_{L,J}(X)$, the expected divergence of the report law from pure noise satisfies
\[
 \lim_{L\to\infty}\frac1V\E_J D_{\rm KL}\left(
 {\cal L}\left(\sqrt h(X-\mu_{L,J}(X))+Z\mid J\right)
 \,\middle\Vert\,{\cal L}(Z)\right)
 =\frac12\int_0^h(M(t)-q)\,dt.
\]
Its limiting right derivative at zero is $(q_*-q)/2$.
\end{theorem}

\begin{proof}
Root the free square uniformly and translate both fields to place the root at the origin. Outside the square fill in independent couplings and arbitrary fixed spins. These laws converge locally to $\nu$. Indeed they are tight by marginal tightness and a union bound with summable errors. Each subsequential limit is stationary by averaging translations. Every fixed window lies in the interior with probability tending to one, so the Gibbs conditional identities pass to the limit on bounded continuous cylinder tests by continuity of the finite Gibbs probabilities. Now apply uniqueness. Independent reports on any fixed window may be added to this convergence.

Fix a bond type and $t>0$. For the lower bound on the squared projection at the root use any bounded continuous predictor $u$ depending on finitely many couplings and reports about that root. The expected squared projection is at least $\E[2u X_e-u^2]$. Use this predictor only where its window fits. Missing bonds have zero contribution. Pass to the local limit and take the supremum over the predictors, which are dense in $L^2$ of the observation field. This gives the corresponding summand of $M(t)$ as a lower bound on the limit inferior. The same lower bound argument applies at $t=0$.

For an upper bound reveal also all true spins outside a fixed centered box $B_r$ around the root. Except on a vanishing fraction of roots, all bonds meeting this box are in the free square. The new predictor is computed from the pins and just those bonds, with the updated coefficients given above. It is a bounded continuous local function. Its limiting second moment is that of the stationary predictor given $J,Y(t),S_{B_r^c}$, by the Gibbs property and Bayes' rule. Send $r$ to infinity and apply Theorem~\ref{th:mix} to the product signals. This proves the first assertion. The same lower and upper approximations in the stationary system show continuity at positive $t$. The local variational lower bounds and the pinned upper bounds are continuous in $t$ by bounded convergence, and their supremum and infimum coincide there.

The pinned upper bounds are also continuous at zero, where their limit in $r$ gives $q_*$. Conversely at every $t>0$ the posterior means are unchanged on adjoining $\HH_*$ by Theorem~\ref{th:mix}. Since $\G\subset\HH_*$, the mean square is at least $q_*$. This proves the right limit. At $t=0$ Gaussian integration by parts gives
\[
 q_L=\frac{|E_L|}{V}-\frac1{\beta V}\sum_{e\in E_L}\E[J_e X_e],
\]
since $\partial_{J_e}\mu_{L,J}(X_e)=\beta(1-\mu_{L,J}(X_e)^2)$. The rooted convergence and uniform integrability give $q_L\to q$. The lower approximation at zero and $q_L\le M_L(t)$ prove the remaining inequalities.

Finally, the derivative of the normalized expected divergence at positive $t$ in finite volume is $(M_L(t)-q_L)/2$ by the Gaussian channel identity \cite[Theorem~5]{GSV} conditional on $J$. Indeed centering at fixed $J$ just translates the reports, and the squared norm of the centered predictor averages to the gain. Integrate from zero, where the divergence vanishes, and pass to the limit by $0\le M_L(t)\le2$. Equation~\eqref{eq:three} gives the right derivative.
\end{proof}

\subsection{A test for site order}

For conditionally independent spins $S,S'$ sampled from the same free Gibbs law at the same couplings let $R_L=V^{-1}\sum_x S_x S'_x$. No noisy observations enter this definition.

\begin{corollary}\label{cor:order}
If $\limsup_{L\to\infty}\E R_L^2>0$, then
\begin{equation}\label{eq:rate}
 \lim_{t\downarrow0}\frac{M(t)-q}{t\log^3(1/t)}=+\infty,\qquad
 \int_0^{1/256}\sqrt{\frac{\log(1/t)}{t(M(t)-q)}}\,dt<\infty .
\end{equation}
In particular a bound $M(t)-q=O(t\log^3(1/t))$ along any sequence tending to zero implies $\E R_L^2\to0$.
\end{corollary}

\begin{proof}
Let $C$ be the covariance matrix of $X$ under $\mu_{L,J}$. Projecting the centered signal linearly on the centered reports at fixed $J$ gives
\[
 M_L(t)-q_L\ge \frac tV\E\tr\big[C^2(I+tC)^{-1}\big].
\]
Indeed the cross covariance is $\sqrt t C$ and the report covariance is $I+tC$. For the minimum maximum-norm distance $d(e,f)$ between endpoints put
\[
 A_L(s)=\E\sqrt{V^{-1}\sum_{d(e,f)\le s}C_{ef}^2}.
\]
If $s\ge1$, there are at most $8(2\lfloor s\rfloor+1)^2\le72s^2$ bonds within distance $s$ of $e$. For unit vectors $v$ supported there, $v^\top C v\le72s^2$ by the trace of the principal block. Thus
\[
 \sum_{f:\,d(e,f)\le s} C_{ef}^2
 =\sup_v |(Cv)_e|^2
 \le(1+72ts^2)[C^2(I+tC)^{-1}]_{ee}
\]
by Cauchy--Schwarz with weight $I+tC$. Summing and applying Jensen gives
\begin{equation}\label{eq:local}
 A_L(s)^2\le 73(M_L(t)-q_L)/t \qquad(0<t\le s^{-2}).
\end{equation}
The spatial comparison here is the one used for an attractive coupling in \cite[Sec.~3]{pressure}. The gain in~\eqref{eq:local} is measured on a single noisy equilibrium sample.

Use the cut estimate \cite[Eq.~(10)]{site} at $\gamma=1/2$. With $s_j=2^{2j+2}$, $n_L=\lfloor\log_2(L^{1/2}/8)\rfloor$, it gives for all large $L$
\[
 (\E R_L^2)^2\le K_\beta/L+K_\beta
 \left(\sum_{\substack{j=1,2,4,8,\ldots\\2j-1\le n_L}}
 \frac{j^{3/2}}{\sqrt j+A_L(s_j)}\right)^{-1}.
\]
The cited left side uses the spatial mean of absolute pair correlations before squaring, which dominates the present one because each correlation has magnitude at most one.

Along a sequence with $\E R_L^2$ bounded below, put $a_j=\limsup_L A_L(s_j)$ on that sequence. Taking finite partial sums first gives $\sum_j j^{3/2}/(\sqrt j+a_j)<\infty$ over these dyadic $j$. Thus $a_j/j^{3/2}\to\infty$ and eventually $\sum_j j^{3/2}/a_j$ has a finite tail. On $[s_{2j}^{-2},s_j^{-2}]$ we have $M(t)-q\ge t a_j^2/73$ by~\eqref{eq:local} and Theorem~\ref{th:limit}. Here $\log(1/t)$ is comparable to $j$ and the interval has logarithmic length $O(j)$. These facts give both conclusions in~\eqref{eq:rate} near zero. Monotonicity of $M$ extends integrability to the stated endpoint.
\end{proof}

This criterion leaves two questions at low temperature. It requires $q_*=q$ for the proposed upper bound to hold, and even that equality would leave the rate of convergence in~\eqref{eq:three} to be determined. The conditional mixing result at fixed positive signal does not settle site order.


\begin{thebibliography}{12}
\small\raggedright\setlength{\itemsep}{3pt}
\bibitem{AW} M. Aizenman and J. Wehr. Rounding effects of quenched randomness on first-order phase transitions. \DOI{10.1007/BF02096933}.
\bibitem{DHP} P. Dario, M. Harel and R. Peled. Quantitative disorder effects in low-dimensional spin systems. \DOI{10.1007/s00220-024-05081-9}.
\bibitem{FPW} H. Furstenberg, Y. Peres and B. Weiss. \href{https://numdam.org/item/AIHPB_1995__31_3_453_0/}{Perfect filtering and double disjointness}. Ann. Inst. H. Poincar\'e Probab. Statist. 31 (1995), 453--465.
\bibitem{GSV} D. Guo, S. Shamai (Shitz) and S. Verd\'u. Mutual information and minimum mean-square error in Gaussian channels. \arxiv{cs/0412108v1}.
\bibitem{LPP} N. Lev, R. Peled and Y. Peres. Separating signal from noise. \arxiv{1312.6843v2}.
\bibitem{area} C. M\'easson, A. Montanari, T. Richardson and R. Urbanke. The generalized area theorem and some of its consequences. \arxiv{cs/0511039v1}.
\bibitem{stationary} Y. R. Pei. A unique stationary law for the couplings and one spin sample in the Edwards--Anderson model. \DOI{10.5281/zenodo.25126003}.
\bibitem{pressure} Y. R. Pei. Link pressure and bond noise in the two-dimensional Edwards--Anderson model. \DOI{10.5281/zenodo.25113913}.
\bibitem{site} Y. R. Pei. Site overlap forces link fluctuations in the two-dimensional Edwards--Anderson model. \DOI{10.5281/zenodo.25110852}.
\bibitem{RvH} P. Rebeschini and R. van Handel. Phase transitions in nonlinear filtering. \DOI{10.1214/EJP.v20-3281}.
\bibitem{Sun} X. Sun, Z.-Q. Wan, S.-K. Jian and H. Yao. Phase transitions in mismatched Bayesian inference for the Ising model. \arxiv{2610.36041v1}.
\end{thebibliography}
\end{document}